\documentclass[11pt,letterpaper]{amsart}
\usepackage[hmargin=1.18in,vmargin=1.01in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,amsthm,microtype}
\usepackage{xcolor}
\definecolor{ink}{HTML}{174862}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,hypertexnames=false,pdfauthor={}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\E}{\mathbb E}

\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\DeclareMathOperator{\Var}{Var}

\DeclareMathOperator{\TV}{TV}

\begin{document}
\title[Strict entropy increments in abelian groups]{Eventual Strict Entropy Increments in Abelian Groups}
\date{Preprint, December 2026}
\begin{abstract}
Let \(S_n\) be the sum of \(n\) independent copies of a discrete
random variable of finite Shannon entropy in an abelian group.
If its support differences have rational rank at least \(d\ge1\),
then \(H(S_n)-(d/2)\log n\) is eventually strictly increasing,
with an inverse-power lower bound on each increment. No moment,
finite generation or torsion hypothesis is needed. In infinite
rank, \(n(H(S_{n+1})-H(S_n))\) tends to infinity.
At full finite rank we identify the limiting constant, including
the torsion contribution, and characterize when it is finite.
The proof separates one infinite cyclic direction at a time,
retaining the entropy increment in the quotient. A small Fisher
information gap would force a function of one input to match many
Gaussian moments despite having a fixed atom. For laws on large
torsion-free sets of bounded doubling and bounded entropy loss
relative to uniform we also prove strictness in dimension one
from the first step.
\end{abstract}
\maketitle

{\small\noindent AI use: This paper was written by GPT-6.3 Astra through interactive prompting by Roelof van Dijk. All mathematical novelty should be attributed to the LLM.\par}
\section{Entropy increments at all orders}

Let \(X\) have a discrete law of finite Shannon entropy on an
abelian group \(G\). We use nats, write \(S_n\) for a sum of
\(n\) iid copies and set
\[
 \Gamma_n(X)=H(S_{n+1})-H(S_n),\qquad
 a_n=\tfrac12\log(1+1/n).
\]
The rational rank of the support differences is the dimension
of their span in \(G\otimes_{\Z}\Q\). This dimension can be
infinite even for laws of arbitrarily small positive entropy.

The rank governs the comparison with the Gaussian increment.
The size of an atom governs the power of the surplus. For
\(0<a<1\) define
\[
 s(a)=\min\{s\in\Z_{\ge1}:(2s+1)4^{-s}\tbinom{2s}{s}>1/a\},
 \qquad R(a)=4s(a).
\]
In particular \(R(a)\le4\lceil a^{-2}\rceil\), since
\(4^{-s}\binom{2s}{s}\ge1/(2\sqrt s)\) by induction.

\begin{theorem}\label{rank}
Suppose this rank is at least \(d\ge1\). Choose atoms
\(x_0,\ldots,x_d\) with the \(d\) differences \(v_i=x_i-x_0\)
rationally independent. Put \(a=\Pr(X=x_0)\),
\(b=\min_{0\le i\le d}\Pr(X=x_i)\), \(R=R(a)\),
and \(H=\sum_{i=1}^d\Z v_i\). For \(n\ge n_0(a,b)\),
\[
 \boxed{\Gamma_n(X)\ge\Gamma_n(X\bmod H)+d a_n+
               d c_a(n+1)^{1-R}.}
\]
Here \(c_a>0\), and the constants are independent of the group,
the locations of the sites and the remaining probabilities.
The base point can be chosen to be a largest atom. In particular
\(e^{2H(S_n)/d}/n\) is eventually strictly increasing. At infinite
rank \(n\Gamma_n(X)\to\infty\).
\end{theorem}

Indeed the differences from any fixed base point span the
same rational space. Increments in a quotient are nonnegative
by conditioning. The infinite-rank conclusion follows by taking
the lower limit for each fixed \(d\) and then increasing \(d\).
The proof of the boxed estimate is in the last section.

A useful special case concerns the real Gaussian benchmark.
\begin{theorem}\label{eventual}
Let \(X\) be any nonconstant discrete random variable of finite
entropy on a torsion-free abelian group. Write \(S_n\) for a sum
of \(n\) independent copies. Suppose two distinct atoms have
probabilities at least \(a\) and \(b\), respectively, with
\(0<b\le a\). Put \(R=R(a)\).
There are \(c_a>0\) and \(n_0(a,b)\) such that for every
\(n\ge n_0(a,b)\),
\[
 H(S_{n+1})-H(S_n)\ge\tfrac12\log(1+1/n)+c_a(n+1)^{1-R}.
\]
In particular \(e^{2H(S_n)}/n\) is eventually strictly increasing.
One may take \(a\) to be the largest atom. A common starting order
and power bound work when \(H(X)\le C\) and
\(\max_x\Pr(X=x)\le1-\delta\) for fixed \(C,\delta>0\).
\end{theorem}

For the last assertion we can suppose \(0<\delta<1\).
The largest mass is at least \(e^{-C}\).
Off that atom there is mass at least \(\delta\), so the second
largest mass is at least \(e^{-C/\delta}\) by summing the
information content on the complement. Theorem~\ref{rank} with \(d=1\) gives the result when the
first atom has mass exactly \(a\). The proof below also works
with a lower bound, as required for uniformity. The argument separates two roles of
the atoms. One atom forbids arbitrarily accurate Gaussian moment
matching, while a second supplies a translation for lattice
interpolation. For families where every atom can become small,
we have the following result starting at the first order.

\begin{theorem}\label{strict}
Fix \(K\ge1\) and \(L\ge0\). There exist \(M_0,c,A>0\) depending only on \(K,L\) with the following property. Let \(X\) be supported on a set \(E\) of \(M\ge M_0\) elements of a torsion-free abelian group. Suppose
\[
 |E+E|\le KM,\qquad H(X)\ge\log M-L.
\]
Write \(S_j=X_1+\cdots+X_j\) with iid inputs. Simultaneously for \emph{every} \(n\ge1\),
\[
 \boxed{H(S_{n+1})-H(S_n)\ \ge\ \tfrac12\log(1+1/n)+c(n+1)^{-A}.} \tag{1}
\]
For uniform inputs the conclusion also holds for every \(M\ge2\) once \(n\ge n_0(K)\), with uniform constants. Thus among uniform laws on sets of size \(M\ge2\) and doubling at most \(K\), all exceptions to the strict inequality have bounded size and bounded level. At those sizes and levels there are only finitely many ordered sum-fibre patterns.

\end{theorem}

\subsection*{Comparison with earlier work}
There are two different limits in the discrete monotonicity
problem. In the first, the law is fixed and one adds more copies.
Sharma, Das and Muthukrishnan \cite[Theorem 3 and the proof of
Theorem 4]{SDM} study the same comparison with \(a_n\).
They give thresholds for binomial laws and use an asymptotic
entropy expansion for the general argument. In the regime of
that expansion the leading sign already gives eventual strictness.
Indeed, writing \(b_n=H(S_n)-\tfrac12\log n\), if
\[
 b_n=C-c n^{-j}+c' n^{-j-1}+o(n^{-j-1}),\qquad c,j>0 ,
\]
then \(b_{n+1}-b_n\sim jc n^{-j-1}\).
We do not claim priority for this consequence. Theorem~\ref{rank}
requires only finite entropy, allows an arbitrary abelian group
and keeps the increment of the quotient. Its threshold depends
only on the two indicated mass bounds. In particular it applies
when no finite positive moment exists in lattice coordinates.
The monotone ratio also implies strict superadditivity of
\(e^{2H(S_n)/d}\) for two sufficiently large block lengths:
compare the ratio at their sum with each of the two ratios.

For lattice laws of finite variance, Gavalakis and Kontoyiannis
\cite[Theorem 1.1 and Sections 3--4]{GK} obtain entropy convergence
and use Bernoulli smoothing. We use the same Bernoulli part
decomposition along a specified displacement. Convergence of
normalized entropy alone gives no sign for adjacent differences.
Castellano and Sekatski \cite[Corollary 12 and Appendix B]{CS}
study rank-dependent lower bounds on the entropy of sums of
real discrete variables. Their prepartition rank on a finite
support equals the rational rank of its differences. Indeed
one can retain a pair from one nonsingleton part and a nonzero
point from each of the other parts. At fixed word length the
part sums determine the multiplicities of the singletons,
then the two remaining multiplicities. This uniqueness is
equivalent to rational affine independence, by clearing
denominators and separating positive and negative coefficients.
Conversely group two members of a rationally affinely independent
set together, including zero there if present, and leave the
others as singletons. This is an admissible prepartition.
The same reasoning applies to each finite rank witness on an
infinite support. The rank coefficient in a lower bound for
\(H(S_n)\) is therefore an antecedent of our result.

In the second limit the summation order is fixed and the input
entropy increases, as in Tao's question \cite[equation (21)]{Tao}.
Gavalakis \cite[Theorems 1 and 3]{Gav} and Fradelizi, Gavalakis
and Rapaport \cite[Theorem 3]{FGR} study this limit for
log-concave or regular lattice inputs, with the dimension factor
under the hypotheses of the latter paper. Liu \cite[Theorem 1.2]{Liu}
proves the fixed-order bound \(a_n-o(1)\) for finitely supported
laws on torsion-free groups. The proof of his hybrid heat inequality
\cite[Theorem 1.7]{Liu} already retains the quotient entropy increment
at infinite time. We adapt his near-period transfer
\cite[Theorem 1.9]{Liu} in Section 5.

For a fixed law the issue is the sign of the error at large
orders. We transfer
scores to arbitrary polynomial accuracy, then use a fixed atom
to force a positive gap larger than the transfer error.

Sections 2 and 3 supply the common analytic tools. Sections 4
and 5 prove Theorem~\ref{strict}. For Theorem~\ref{rank} one
can proceed directly from Section 3 to Sections 6 and 7. The
localization there makes the comparison independent of the range.
Retaining the conditional Fisher gap all the way to infinite heat
allows one to keep the entropy increment of the quotient.

For the bounded-doubling assertion the two ingredients are a strict real entropy inequality with a power bound from a single nonzero cumulant, and a comparison of adjacent lattice entropies with Gaussian-smoothed entropies to arbitrary polynomial order. For the latter we interpolate the binomial component of each \emph{sum} separately. Those two interpolated laws need not be convolution powers. The leave-one-out variance calculation takes place on the original iid probability space. This distinction makes the comparison possible.

\subsection{An integer model}

Put \(r=n+1\). The subgroup generated by \(E\) is free abelian
of finite rank. Choose an integer linear functional separating all
distinct sums of each length through \(r\), by avoiding finitely many
hyperplanes. Apply Green--Ruzsa \cite[Theorem 1.1]{GR} to the resulting
integer set. Its containing coset progression has trivial finite
subgroup. Translate and symmetrize the box, losing at most a bounded
factor depending on \(K\). By Tao--Vu \cite[Corollary 1.11]{TV}
it lies in a \(2r\)-proper symmetric progression of rank \(d\le d_0=O_K(1)\)
and size \(O_K(r^{d_0} M)\), where \(d_0\) is the original rank
before properization. Round each half-width down to an integer \(L_i\)
and delete zero coordinates. This preserves the image and only shrinks
the dilated box, so \(2r\)-properness persists. Use mixed radices \(4rL_i+1\)
on the coordinates in \([-L_i,L_i]\). The encoding separates all
coordinates on the \(2r\) dilation. Thus the original and encoded sums
agree in exactly the same pairs of words of each length at most \(r\).
The product of radices is at most \((2r)^d\prod_i(2L_i+1)\).
After translation we have a set
\[
 B\subset [0,C_K r^{b_K}M]\cap\mathbb Z,\quad |B|=M,\quad |B+B|\le KM.
\]

Carry the probabilities along this bijection. The distributions of
the sums at each required length have exactly their old lists of
masses. We reuse \(X\) for the new variable.

\subsection{A repeated difference and a cumulant bound}
For any set \(F\) of sites carrying probability \(u>0\), binary coarse graining of relative entropy gives \(u\log(M/|F|)\le L+\log 2\). Hence the sites with \(p_x\ge1/(2M)\) form a set \(C\) of size at least \(\delta M\), for \(\delta=\exp(-2L-2\log 2)\). The same cardinality bound holds for every set of mass at least \(1/2\).
For large \(M\), at least a constant times \(M^2\) ordered pairs of \(C\) have separation at least \(\delta M/8\), by counting the sites in a short integer interval. Since \(|C-C|\le|B-B|\le K^2 M\) by the Ruzsa triangle inequality, a positive difference \(q\ge\delta M/8\) occurs on \(\gg_{K,L} M\) edges. The edges of step \(q\) form paths and have a matching containing at least half the edges. Remove mass \(1/(2M)\) at each endpoint of each matched edge. This exhibits a mixture of total weight \(\beta\gg_{K,L}1\) of fair two-point laws with the \emph{same} difference \(q\), plus point masses. For uniform inputs and bounded \(M\ge2\), a single extreme pair gives the same conclusion after changing constants.

In particular \(\operatorname{sd}(X)\gg_L M\) for large \(M\), also seen by counting sites within two standard deviations. For uniform inputs this holds down to \(M=2\). For the selected \(q\), \(X/q\) has diameter \(O_{K,L}(r^{b_K})\) and variance at least \(\beta/4\).

We need a uniform obstruction to Gaussian approximation. Take \(Z=X\) or \(Z=X+sU\) for \emph{any} \(s>0\) and independent \(U\) uniform on \([0,1]\). Put \(\sigma=\operatorname{sd}(Z)>0\) and \(W=(Z-\mathbb EZ)/\sigma\). There are \(R=R(K,L)\ge3,\ \lambda=\lambda(K,L)>0\) such that
\[
 \max_{3\le k\le R}|\kappa_k(W)|\ge\lambda. \tag{2}
\]
Indeed \(F=B\cap[\mathbb EX-2\sigma,\mathbb EX+2\sigma]\) has mass at least \(3/4\), hence size at least \(\delta M\). For any sites separated by more than \(4\sigma\), their translates of \(F\) are disjoint in \(B+B\). There are at most \(K/\delta\) such sites. The standardized centered uniform component has absolute value at most \(\sqrt3\). Consequently the support of \(W\) must miss one of any fixed collection of more than \(K/\delta\) open unit intervals with centers \(10,20,30,\ldots\). Weak convergence to the standard Gaussian is impossible. If (2) failed, a diagonal sequence would have every fixed cumulant of order at least three tending to zero. The moment-cumulant identities give convergence of all moments to the Gaussian moments, forcing weak convergence by moment determinacy. This proves (2). Also \(|W|\le C_{K,L}r^{b_K}\) in both cases by the variance lower bound.

\section{A strict continuous increment}

Let \(W\) be centered with variance one, bounded by \(D\ge1\), satisfying (2). Let \(T_j(t)\) sum \(j\) independent copies of \(W+\sqrt t G\) for independent standard normal \(G\). For \(0<t_0\le T\), \(T\ge rD^2\), we claim
\[
 h(T_r(t_0))-h(T_{r-1}(t_0))-\tfrac12\log(r/(r-1))
 \ \ge\ c_R\lambda^2 r^{1-R}T^{-R}. \tag{3}
\]
The same holds at zero for bounded compactly supported densities. Here and below \(J\) denotes location Fisher information.

We detail the projection calculation since it will be used with
approximate scores below. For independent identically distributed
smooth inputs the score of a sum is the conditional mean of the
score of any nonempty partial sum given the full sum. Differentiate
the convolution integral to see this. Let \(A_i\) be the score of
the sum omitting input \(i\), let \(\bar A\) be their average and
let \(B\) be the full score. The projection property gives
\(\E(\bar A-B)^2=\E\bar A^2-\E B^2\).
A symmetric kernel on \(r-1\) independent inputs splits orthogonally
into its mean and functions indexed by nonempty subsets of the inputs.
Explicitly, on subset \(S\) use the alternating sum over \(T\subseteq S\)
of the conditional expectation given \(T\), with sign
\((-1)^{|S|-|T|}\). Integration in any one coordinate of \(S\)
kills that term. Orthogonality follows by choosing a coordinate of
the symmetric difference. For each fixed subset of size \(k\)
the average over omissions retains the term with factor \((r-k)/r\).
Hence its contribution to \(\E\bar A^2\) is the corresponding squared
factor times its variance. In particular
\(\Var(\bar A)\le (r-1)\Var(A_1)/r\).
For \(t>0\), put \(G_t=(r-1)J(T_{r-1}(t))-rJ(T_r(t))\). Subtracting the contributions just computed gives \(G_t=rP+B_*\). In this formula \(P\) is the mean square difference between the average of the leave-one scores and the full score \(\rho(T_r(t))\). If a level \(k\) of the leave-one kernel has squared norm \(v_k\) per subset, its contribution to \(B_*\) is
\((r-k)(k-1)\binom rk v_k/r\).
Its contribution to the squared norm of the average is
\(((r-k)/r)^2\binom rk v_k\).
For \(k\ge2\) the latter is at most the former. Discarding all levels above one and taking the squared triangle inequality shows that the full score is within squared error \(2G_t\) of a sum of one-input functions. This includes \(r=2\).

Condition on all original values \(W_i\). Put \(z=r^{-1/2}\sum G_i\), \(a=\sum W_i/\sqrt{rt}\), \(f(x)=\rho(\sqrt{rt}\,x)\). The full score is \(f(a+z)\). In Gaussian \(L^2\) the projection of a normalized Hermite polynomial of degree \(k\ge1\) in \(z\) onto additive functions of the individual \(G_i\) has squared norm \(r^{1-k}\), by conditioning on each \(G_i\) and using the Hermite generating function. For \(k\ge2\) this is at most \(1/2\). Orthogonality therefore yields
\[
 \mathbb E_a \inf_{\ell\ {\rm affine}}\|f-\ell\|_{L^2(N(a,1))}^2\le4G_t.
\]
For \(t\ge rD^2\) all \(|a|\le1\). Take a single affine least-squares fit \(\ell_*\) on \([-1,1]\) with Lebesgue measure. For each optimal \(\ell_a\) above,
\(\|\ell_*-\ell_a\|_{L^2(N(a,1))}\le C\|\ell_*-\ell_a\|_{L^2[-1,1]}\le C'\|f-\ell_a\|_{L^2(N(a,1))}\).
The first bound is uniform equivalence on the two-dimensional affine space, the second uses optimality and the uniform density floor. Thus the mean squared error for one affine fit is \(O(G_t)\).

By score integration by parts the best affine approximation to the full score is \(-x/[r(1+t)]\). For \(V=T_r(t)/\sqrt{r(1+t)}\) this gives
\[
 \mathbb E|\rho_V(V)+V|^2\le C r(1+t)G_t.
\]
On this heat range \(V\) is a bounded shift of a Gaussian of variance at most one, with shift bounded by one. Testing the last inequality against \(V^{j-1}\) bounds
\(\left|\mathbb EV^j-(j-1)\mathbb EV^{j-2}\right|\) by \(C_j\sqrt{r(1+t)G_t}\). Recursion and the moment-cumulant polynomials on bounded moment vectors give the same bound up to \(C_R\) for each \(|\kappa_j(V)|,\ 3\le j\le R\). Yet
\[
 \kappa_j(V)=r^{1-j/2}(1+t)^{-j/2}\kappa_j(W).
\]
Using (2) gives \(G_t\ge c_R\lambda^2r^{1-R}(1+t)^{-R-1}\). Since the total noise variance for \(j\) summands is \(jt\), the heat equation and integration by parts give \(\partial_t h(T_j(t))=jJ(T_j(t))/2\). At positive times Gaussian convolution of a bounded input justifies differentiation and the boundary terms vanish. The left side of (3) equals \(\frac12\int_{t_0}^\infty G_t\,dt\) by de Bruijn and the Gaussian limit at infinite heat. The latter follows by bounding entropy between that of the noise and the same-variance Gaussian. Integration on \([T,2T]\) proves (3). At the zero endpoint the bounded density converges in
\(L^1\) under smoothing. On compact intervals boundedness and
continuity of \(x\log x\) at zero give entropy convergence.
Outside a fixed enlargement of the support a common Gaussian
envelope for sufficiently small times controls the tails by
\(|x\log x|\ll\sqrt x\) for \(0\le x\le1\).

\section{Comparison to every polynomial order}

\begin{lemma}\label{heat}
Let \(Y=(D_0,V_0)\) take finitely many values in \(F\times\mathbb R\), with \(F\) a discrete abelian group. Suppose \(V_0\bmod1\) is a homomorphic function of \(D_0\) into \(\mathbb R/\mathbb Z\), \(|V_0|\le C n^b\), and the law is a mixture containing weight at least \(\beta_0>0\) of fair pairs of the form \((d,x),(d,x+1)\). Let \(P_j(t)\) be the law of the sum of \(j\) iid copies with independent Gaussian variance \(t\) added to each real coordinate. Write \(h_F\) for entropy with counting measure in the label and Lebesgue measure in the real variable. Then, for every \(N>0\), \(r=n+1\),
\[
 H(P_r(0))-H(P_n(0))\ \ge\
 h_F(P_r(1))-h_F(P_n(1))-O_{N,C,b,\beta_0}(n^{-N}). \tag{4}
\]

\end{lemma}
Only finitely many labels are occupied at each level. The law, group and mixture may vary with \(n\). We write \(\varepsilon_\infty\) for an error bounded in absolute value by \(C_N n^{-N}\) for every fixed \(N\). Polynomial factors preserve this convention.

\subsection{Smooth replacements within each label}
For \(j=n,r\), expose which pair or singleton each summand uses, splitting any residual mass into singletons. Given this information the sum has a fixed label \(d\) and its real part is \(u+\operatorname{Bin}(m,1/2)\). The total weight of components with \(m<\beta_0 n/2\) is exponentially small by the binomial tail bound. All components of label \(d\) lie on a common coset \(\Lambda_d\) of \(\mathbb Z\).

We construct smooth densities \(F_j(0)\) with exactly the original label masses \(w_{j,d}\). For each typical component use the continuous extension
\[
 b_m(x)=\frac{2^{-m}\Gamma(m+1)}{\Gamma(x+1)\Gamma(m-x+1)}
\]
on the central region. Multiply it by a smooth cutoff equal to one for \(|x-m/2|\le\sqrt m\log^2 n\), zero beyond twice this radius, obtained by rescaling a fixed compact bump. Translate by \(u\). Denote this unnormalized density by \(g\). Ignore atypical components temporarily. Use the broad density
\[
 l_n(x)=c_0 n^{-1/2}\exp(-\sqrt{1+x^2/n}).
\]
In each typical component add \(e^{-\log^2 n}l_n(x-u-m/2)\) to \(g\) and normalize the result. In an atypical component use \(l_n(x-u-m/2)\) alone. Finally mix each conditional density in every occupied label with weight \(e^{-\log^2 n}\) of \(l_n(x)\) centered at zero. Keep the label probabilities unchanged. These definitions are for sufficiently large \(n\).

Here are details of the estimates used below.

On the cutoff support \(|(\log b_m)'|\ll\log^2 n/\sqrt n\) by symmetry and the second derivative bound. For \(k\ge2\), \(|(\log b_m)^{(k)}|\ll_k m^{1-k}\) follows from the polygamma series, since both arguments are comparable to \(m\). Thus \(|b_m^{(k)}|\ll_k n^{-k/3} b_m\) for fixed \(k\). The central height is \(O(m^{-1/2})\) by Stirling, and \((\log b_m)''\le-c/m\) there by the same series. Hence the cutoff transition has height \(O(m^{-1/2}e^{-c\log^4 n})\), negligible even compared with the translated added density of weight \(e^{-\log^2 n}\) on that region. Derivatives landing on the cutoff obey the same comparison. The derivatives of \(l_n\) divided by \(l_n\) are \(O_k(n^{-k/2})\). Consequently after normalization, mixing and convolution with Gaussian variance \(jt\), the resulting \(F_j(t)\) satisfies pointwise
\[
 |\partial_x^k F_j(t)|\le C_k n^{-k/3} F_j(t),\qquad 0\le t\le1,\quad k\ge1. \tag{5}
\]
The unit lattice quadrature bound
\[
 \left|\sum_{x\in a+\mathbb Z} f(x)-\int f\right|\le C_k\|f^{(k)}\|_1,\qquad k\ge2
\]
follows by periodizing and integrating the nonconstant Fourier coefficients by parts. For the cutoff \(g\), \(\|g^{(k)}\|_1\le C_k n^{-k/3}\) by the preceding Gaussian envelope and derivative estimates. Its samples on the component lattice sum to \(1+\varepsilon_\infty\) by the ordinary binomial tail estimate. Thus \(\int g=1+\varepsilon_\infty\), justifying the normalization with superpolynomial accuracy. The samples of the broad density have bounded sum uniformly in the coset, also with any fixed polynomial weight at polynomial cost. In particular for each fixed \(a\ge0\),
\[
 \sum_d\sum_{x\in\Lambda_d}(1+|x|)^a
 |F_j(0;d,x)-P_j(0)\{(d,x)\}|=\varepsilon_\infty. \tag{6}
\]
Atypical components contribute exponentially small total weight times polynomial cost, regardless of their conditional probabilities in individual labels. All fixed absolute moments of \(F_j(t)\) and \(P_j(t)\) have polynomial bounds.
For each occupied label the absolute logarithm of the \emph{conditional} density \(F_j(t;d,x)/w_{j,d}\) is bounded by \(C n^p(1+x^2)\) for some fixed \(p\). This follows from the last broad component and the uniform density upper bound, integrating the heat kernel over shifts of size at most \(2\sqrt r\). By (5), derivatives of positive order \(k\) of this logarithm are \(O_k(n^{-k/3})\). These estimates do not involve \(\log w_{j,d}\).

\subsection{Test functions and endpoints}
If smooth tests \(a(d,x)\) satisfy
\[
 |\partial_x^k a(d,x)|\le C_k n^{p-k/3}(1+|x|)^p,\qquad k\ge0
\]
for a fixed \(p\) independent of \(k\), then uniformly for \(0\le t\le1\)
\[
 \mathbb E_{P_j(t)}a=\mathbb E_{F_j(t)}a+\varepsilon_\infty. \tag{7}
\]
At zero apply (6) and quadrature to \(F_j(0;d,\cdot)a(d,\cdot)\), summing the derivative integrals over labels. Leibniz and (5) give a fixed polynomial cost times \(n^{-k/3}\). For positive times average the test over the heat shift first. This increases the polynomial cost by a fixed power independent of \(k\). The same reasoning permits averaging over an extra independent \(Y\) with its heat noise, including the corresponding label translation.

At zero,
\[
 H(P_j(0))=h_F(F_j(0))+\varepsilon_\infty. \tag{8}
\]
To see this, separate the common label entropy. For the conditional masses \(u\) and conditional density samples \(v\) on their lattice, the difference between \(-u\log u\) and \(-u\log v\) is controlled by \(|u-v|(1+\log^+(1/v))\) for \(0\le u\le1,\ v>0\). For \(u<v\) use \(\log x\le x-1\), and for \(u\ge v\) integrate the derivative of \(u\log(u/v)\) starting at \(v\). Apply (6) with the label weight and the conditional log bound, then (7) for the conditional log. This avoids any loss depending on the size of \(F\).

At the hot endpoint,
\[
 h_F(P_j(1))=h_F(F_j(1))+\varepsilon_\infty. \tag{9}
\]
Indeed the two laws are within \(\varepsilon_\infty\) in \(L^1\) weighted by \(1+x^2\). Test against any measurable function bounded by \(1+x^2\) after convolution with Gaussian variance \(j\). Differentiating the Gaussian gives the test bounds at zero with \(j^{-k/2}\) decay and a fixed polynomial prefactor. Apply (7) at zero and use weighted duality. Both conditional log densities at time one are polynomially bounded in \(n\) times \(1+x^2\), for the true law because it is a mixture of variance-\(j\) Gaussians with polynomially bounded centers. Integrating the derivative of \(u\log u\) between the two conditional densities proves (9).

\subsection{Transferring the score inequality}
\begin{proof}[Completion of Lemma~\ref{heat}]
Write \(s_j=\partial_x\log F_j(t)\), \(J_j=\int s_j^2 F_j(t)\), where integrals include the label sum. Work on the actual iid inputs at time \(t\). Let \(Z\) be their full sum, \(Z_i\) the sum omitting input \(i\), \(A_i=s_n(Z_i)\), \(B=s_r(Z)\). Scores can be defined as zero on unoccupied labels. Equations (5) and (7) give
\[
 \mathbb EA_i=\varepsilon_\infty,\qquad
 \mathbb EA_i^2=J_n+\varepsilon_\infty,\qquad
 \mathbb EB^2=J_r+\varepsilon_\infty.
\]
Crucially,
\[
 \mathbb E A_iB=J_r+\varepsilon_\infty. \tag{10}
\]
Let \(Q\) be the true omitted input law with its Gaussian noise, and \(b(z)=\int s_r(z+y)\,dQ(y)\). Replace the law of \(Z_i\) by \(F_n(t)\) in \(\mathbb E s_n(Z_i)b(Z_i)\) using (7). Integrate by parts to get \(-\int b' F_n(t)\), then replace back using (7). This gives \(-\mathbb E s'_r(Z)\). One more use of (7) and integration by parts gives \(J_r+\varepsilon_\infty\). All tests satisfy the derivative estimates by (5), including at zero heat. The integrations have vanishing boundary terms by the tails of the replacements.

By Hoeffding orthogonality the average \(\bar A=r^{-1}\sum A_i\) has variance at most \((r-1)\operatorname{Var}(A_1)/r\). Indeed at level \(k\ge1\) the ratio is \((r-k)/r\). Expanding \(0\le\mathbb E(\bar A-B)^2\) and using (10) gives
\[
 rJ_r\le (r-1)J_n+\varepsilon_\infty. \tag{11}
\]
The real-coordinate heat derivative of \(h_F(F_j(t))\) is \(jJ_j/2\) by integration by parts. All densities are positive in occupied labels and the preceding estimates give integrability up to both endpoints. Integrate (11) from zero to one and use (8) and (9) to obtain (4).

\end{proof}
\section{Proof at large orders}
Use the repeated difference \(q\) from Section 1. Set \(Y=(X\bmod q,X/q)\) with \(F=\mathbb Z/q\mathbb Z\). The real fractional part is the residue divided by \(q\) modulo one. A matched pair in Section 1 gives exactly the pair required in Section 3, and \(X/q\) is polynomially bounded in \(n\). The discrete sum of the pairs at zero determines and is determined by the original sum in the model. Apply (4).

The hot hybrid increment is mutual information between the last hot input and the full hot sum. Project both to the real coordinate. By data processing the hybrid increment dominates the real entropy increment for the input \(X/q+G\). For \(W=(X-\mathbb EX)/\operatorname{sd}(X)\) the latter is precisely the increment in (3) at \(t_0=1/\operatorname{Var}(X/q)\ll_{K,L}1\), by common scaling. Choose \(T=\max(1,t_0,rD^2)\) with \(D=C_{K,L}r^{b_K}\). Equation (3) yields a surplus at least \(c_{K,L}r^{-A}\), where one may take
\[
 A=(2+2b_K)R-1.
\]
Use any \(N>A\) in (4) and enlarge the level threshold. This proves (1) for all \(n\ge n_0(K,L)\), for every sufficiently large \(M\), and for uniform inputs for every \(M\ge2\).

\section{The remaining orders}
Fix \(n<n_0\). The interval model now has length at most \(C_{K,n}M\). We show that for every \(\epsilon>0\), once \(M\) is sufficiently large, there is a positive integer \(s\) with
\[
 {\rm TV}(S_r+s,S_r)\le\epsilon. \tag{12}
\]
Here and for the rest of the proof \(S_j\) denotes sums in the interval model. 

We combine the Fourier recurrence argument of Tao
\cite[Section 6]{Tao} with the dissociated spectrum argument of
Green and Ruzsa \cite[Section 3]{GR}. Two relative entropy bounds
control the density cutoff and the number of frequencies separately.
This allows different laws for the two bounds and a common period
for several directions. Write \(u\) for Haar probability on a compact
abelian group and use relative entropy in nats.

\begin{prop}\label{bohr}
Let \(p,w,\nu\) be probability measures with \(D(p\Vert u)\le C\)
and \(D(w\Vert u)\le C'\). Suppose
\[
 |\widehat\nu(\chi)|\ge\eta\quad\Longrightarrow\quad
 |\widehat w(\chi)|\ge a,\qquad 0<\eta<1/2,\quad 0<a\le1 .
\]
There are \(l\le C'/\kappa(a)\) characters \(\chi_i\), where
\(\kappa(a)=((1+a)\log(1+a)+(1-a)\log(1-a))/2\) by continuity,
such that every \(v\) with
\(|\chi_i(v)-1|\le\eta/\max(1,l)\) for all \(i\) satisfies
\[
 \TV(\tau_v(p*\nu),p*\nu)
 \le\inf_{R>1}\left(\eta\sqrt R+\frac{C+1/e}{\log R}\right).
\]
Here \(\tau_v\) denotes translation. For any \(k\) prescribed directions
\(e_j\), one integer \(1\le s\le
\lceil2\pi\max(1,l)/\eta\rceil^{kl}\) works simultaneously for
\(v=se_j\) in all directions.
\end{prop}
\begin{proof}
Choose a maximal dissociated family among the nontrivial characters
above the threshold for \(\nu\). Dissociation means there is no nonzero
relation with coefficients in \(\{-1,0,1\}\). For every finite such
family choose phases so \(X_i=\Re(z_i\chi_i)\) has expectation
\(a_i=|\widehat w(\chi_i)|\) under \(w\). The product
\(\prod_i(1+t_iX_i)\), \(0<t_i<1\), integrates to one under \(u\)
by dissociation. Nonnegativity of relative entropy with respect to
this density gives
\[
 C'\ge\sum_i\E_w\log(1+t_iX_i)
 \ge\sum_i\left[\tfrac{1+a_i}2\log(1+t_i)
               +\tfrac{1-a_i}2\log(1-t_i)\right].
\]
The second inequality uses the endpoint chord. Take \(t_i\to a_i\),
giving the asserted bound on cardinality and ensuring that greedy
selection terminates. Maximality represents every character above
threshold by a product of the selected characters with exponents
in \(\{-1,0,1\}\). Telescoping therefore bounds its displacement by
\(\eta\). The operator \(Tg=(\tau_v-1)(g*\nu)\) has \(L^2\) norm
at most \(2\eta\) by the Fourier multiplier bound, and \(L^1\) norm
at most two. Split the density of \(p\) at height \(R\).
The lower part has \(L^2\) norm at most \(\sqrt R\) and the upper
part has mass at most \((C+1/e)/\log R\) since \(x\log x\ge-1/e\).
Apply the two operator bounds and divide by two. Finally divide
each of the \(kl\) phase circles into the indicated number of arcs.
Among the phase tuples of consecutive multiples starting at zero
through the number of boxes, two lie in the same box. Subtract the
indices to obtain \(s\).
\end{proof}

Apply the proposition on a cyclic group of order
\(N=\lceil 3r(C_{K,n}+1)M\rceil\) containing our interval model
in \([0,C_{K,n}M]\). Take \(p=w\) equal to the law of \(X\) and
\(\nu=p^{*(r-1)}\). Both entropy bounds are at most
\(\log(N/M)+L\), and \(a=\eta^{1/(r-1)}\) suffices.
With \(R=1/\eta\) the error tends to zero as \(\eta\) decreases.
Choose \(\eta\) first. Taking \(e_1=1\) produces \(s\) bounded
independently of \(M\), so for large \(M\) neither sum nor its
translate wraps. This proves (12).

Use iid copies of the hybrid input \((X\bmod s,X/s+U)\). Write \(\sum_{i\le j}U_i=K_j+V_j\) with integer \(K_j\) and \(V_j\) uniform on \([0,1)\). Given the residue, subtract its representative divided by \(s\) from the sum's real coordinate. Splitting into integer and fractional parts gives the exact hybrid sum entropy
\[
 H(S_j+sK_j\mid V_j)=H(S_j)+D_j,\qquad
 D_j=I(K_j;S_j+sK_j\mid V_j)\ge0.
\]
The label has been included on the left because \(S_j+sK_j\) recovers it. The translates \(S_r+ks\), \(0\le k<r\), have common submass at least \(1-(r-1)\epsilon\). Indeed subtract the pointwise minimum from the first law and telescope the positive parts of successive differences. Split the channel into a common output independent of \(k\) and a residual channel, revealing the independent branch flag. Thus \(D_r\le(r-1)\epsilon\log r\).

The hybrid increment dominates the scalar increment of \(X+sU\) by the same mutual information projection as in Section 4. Equations (2) and (3) at zero give a strictly positive surplus \(c_{K,L,n}\) uniform in \(s,M\). Therefore the discrete increment has surplus at least \(c_{K,L,n}-(r-1)\epsilon\log r\). Choose \(\epsilon\) to retain half the surplus. Taking the maximum size threshold and minimum positive constant over the finite set of remaining levels proves (1). 

\subsection{A variance consequence}
For \(m>n\), summation gives \(H(S_m)-H(S_n)\ge\frac12\log(m/n)+c\sum_{j=n+1}^m j^{-A}\). In particular, \(e^{2H(S_j)}/j\) increases strictly. In \(\mathbb Z\), if the lattice span is \(d\), comparison at infinity with the Gaussian entropy upper bound after adding one independent unit uniform to \(S_m/d\) gives
\[
 H(S_n)\le \tfrac12\log(2\pi e\, n\operatorname{Var}(X)/d^2)
       -c\sum_{j>n}j^{-A}.
\]

\section{One earlier overlapping power}

The comparison above can be localized in the real coordinate. This
removes the dependence on the range when a single earlier convolution
has overlap with one of its translates. We use letters \(p_j\) for
sum laws in this section.
For a probability mass function \(p\) on an abelian group let
\[
 \omega_d(p)=\sum_x\min(p(x),p(x+d)),\qquad \omega(p)=\sup_{d\text{ of infinite order}}\omega_d(p).
\]
For an empty family set \(\omega(p)=0\). We abbreviate
\(\Gamma_n(X)\) to \(\Gamma_n\).
Write \(p_j\) for the law of \(S_j\), the sum of \(j\) iid copies of a finite-entropy discrete variable \(X\). Put \(\Gamma_j=H(S_{j+1})-H(S_j)\) and \(a_j=\frac12\log(1+1/j)\).

\begin{theorem}\label{overlap}
For every \(N>0\) there is an absolute \(C_N\) such that, for every \(1\le k\le n\),
\[
 \boxed{\Gamma_n\ge a_n-C_N\big(1+\lfloor n/k\rfloor\,\omega(p_k)\big)^{-N}.} \tag{13}
\]
More precisely, for any infinite-order \(d\in G\),
\begin{equation}\label{quotient}
 \Gamma_n(X)\ge\Gamma_n(X\bmod\Z d)+a_n
             -C_N(1+\lfloor n/k\rfloor\omega_d(p_k))^{-N}.
\end{equation}
\end{theorem}

We give two consequences in the torsion-free case.

First, if \(H(X+X')-H(X)\le D\) and \(H(X)\ge2e^D(D+2\log 2)\), then
\[
 \Gamma_n\ge a_n-C_N(1+ne^{-2D}/8)^{-N} \tag{14}
\]
for every \(n\), with no support hypothesis. The same holds at bounded entropy when \(\|p_1\|_\infty\le e^{-D}/2\).
Second, if along a sequence \(n\to\infty\) one has \(a_n-\Gamma_n\ge n^{-B}\) for fixed \(B\), then for every \(\epsilon>0\), eventually
\[
 \omega(p_k)\le k n^{-1+\epsilon}\quad(1\le k\le n).
\]
In particular, for any fixed \(0<\delta<1\) every earlier \(k\le n^{1-\delta}\) must obey
\[
 \Gamma_k\ \ge\ -\log\left(\|p_1\|_\infty+\sqrt{2\omega(p_k)}\right). \tag{15}
\]
This follows from the affinity argument below with first input \(X\) and second input \(S_k\). For example, when \(\|p_1\|_\infty\le n^{-\delta/2}\), this requires \(\Gamma_k\ge (\delta/2-o(1))\log n\) throughout that range. The fixed-level growth would have to persist through polynomially many levels before dropping to \(O(1/n)\).

\subsection{Recovering an overlap}
Let \(p=p_1\), \(v=p_k\), \(w=p*v\), and \(u_x=\sqrt{v(\cdot-x)}\) in \(\ell^2\). The conditional divergences satisfy \(\mathbb E_{x\sim p}D_{\rm KL}(v(\cdot-x)\Vert w)=\Gamma_k\). Jensen applied to the square root likelihood ratio gives
\[
 \|\mathbb E u_X\|_2^2\ge\langle \mathbb E u_X,\sqrt w\rangle^2
 \ge e^{-\Gamma_k}.
\]
The left side is the expected affinity between two independent translates. Equal inputs contribute \(\sum p(x)^2\le\|p\|_\infty\). For distinct inputs in the torsion-free case the affinity is at most \(\sqrt{2\omega(v)}\), by Cauchy-Schwarz on the pointwise minimum and maximum. This gives (15) at every level in a torsion-free group. In particular \(\omega(p)\ge e^{-2D}/8\) if \(\|p\|_\infty\le e^{-D}/2\) and \(\Gamma_1\le D\).

For an atom of mass \(a<1\), condition on both indicators of hitting that atom in \(X,X'\). Unless both hit, the conditional sum has entropy at least that of \(X\) off the atom, by independence and entropy increase under convolution. Hence \(H(X+X')\ge(1+a)(H(X)-h_{\rm bin}(a))\), giving \(aH(X)\le D+2\log 2\). This proves the claimed sufficient entropy threshold. 

\subsection{Interpolation with a random number of pairs}
\begin{proof}[Proof of Theorem~\ref{overlap}]
First take finite support. Fix an infinite-order element \(d\)
and work in the finitely generated subgroup spanned by the
support and \(d\). Choose an additive function \(w\) into \(\R\)
with \(w(d)=1\), by linear algebra on the rationalization.
Use the hybrid input
\[
                 (D,W)=(X\bmod\Z d,w(X)).
\]
This map is injective, including on all sums. Its real part
modulo one is a homomorphic function of the label. Although the
quotient may be infinite, only finitely many labels occur at
each of the two levels under consideration. All estimates of
Section 3 use only the occupied labels and the common lattice
coset within each label. They apply unchanged with counting
measure on this quotient.

For bounded \(m_*=\lfloor n/k\rfloor\omega_d(p_k)\),
including zero overlap, the quotient comparison follows by
enlarging \(C_N\), since applying the quotient to both
arguments of \(I(X_{n+1};S_{n+1})\) gives the quotient
increment. For the rest of the proof suppose \(m_*\) large
and write \(\beta=\omega_d(p_k)>0\). Allocate half the minimum of the two endpoint masses to each endpoint of every edge of difference \(d\). At most the available mass is allocated at a site. This realizes each \(k\)-block as a mixture of total weight \(\beta\) of fair pairs at unit real displacement in one label, and residual singleton choices. As in the construction of \cite[Section 4]{GK}, this is a
decomposition of the marginal law. It will only be used to
construct interpolating densities, never to change the joint
law of overlapping partial sums in a score calculation.
For either \(j=n,n+1\) group the first \(k\lfloor n/k\rfloor\) inputs into these blocks and expose the remaining inputs as singletons. Write
\[
 m_*=\beta\lfloor n/k\rfloor,\qquad r=n+1 .
\]
At both levels the number of selected fair pairs has mean \(m_*\), and conditional real sums are translates of binomials. We use Gaussian variance \(m_*/n\) \emph{per original input} at the hot endpoint. This keeps both total heat variances between \(m_*\) and \(2m_*\). Integrate in per-input heat time \(0\le t\le m_*/n\).

Construct the smooth replacements as in Section 3.1 above, with \(m_*\) in place of its scale \(n\), treating counts outside \([m_*/2,2m_*]\) as atypical. The atypical weight is \(O(e^{-c m_*})\). For the atypical components expose the binomial outcome too, producing singleton components. For the moment omit the final broad density centered at zero in each label. Each component is localized about its own center \(z\), the mean for a typical component and the singleton location otherwise. The derivative ratio bounds hold with \(m_*^{-a/3}\) for derivative order \(a\). The integrated and sampled absolute errors against bounded smooth tests are \(O_N(m_*^{-N})\) for every \(N\) by the same quadrature proof, uniformly in all centers. Here the tests and their derivatives of order \(a\) are bounded in absolute value by \(C_a m_*^{-a/3}\). Only bounded tests are needed for the score calculation, including products and translates. Independent averaging preserves these bounds regardless of the shift size.

\emph{Endpoint localization.}
To justify the entropy comparisons for arbitrary distances, fix a desired accuracy \(m_*^{-N}\). Partition the line into intervals of length \(W=m_*^{N+6}\) with a common shifted origin, and let \(I\) be the index of the interval containing the component center \(z\). Retain \(I\) temporarily as an additional label for the two endpoint estimates. In each occupied joint label (original residue, \(I\)), mix the replacement at time zero with weight \(e^{-\log^2 m_*}\) of the broad density of Section 3.1 centered at the interval midpoint. Evolve this entire mixture with the stated heat. This final addition preserves the derivative and bounded-test comparisons after forgetting \(I\).

Within a joint label subtract the interval midpoint. Each true
component now lies within \(W/2+2m_*\) of zero before heating.
All its points still lie in one translate of \(\Z\) common to the
joint label. Atypical binomials were split into singletons
\emph{before} assigning the interval. This is important when
their original lengths greatly exceed \(m_*\).

Here are the uniform bounds for this localization. Put \(M=m_*\)
and write \(p_\lambda\) for a conditional lattice law in a joint
label of mass \(w_\lambda\), \(f_\lambda\) for its smooth
replacement, and \(\Lambda_\lambda\) for its lattice. For every
fixed \(a,A\ge0\) we have
\[
 \sum_\lambda w_\lambda\sum_{x\in\Lambda_\lambda}
  (1+|x|)^a |f_\lambda(x)-p_\lambda(x)|=O_{a,A,N}(M^{-A}).
\]
Indeed the central cutoff, normalization and broad components
in Section 3.1 cost at most a polynomial in \(M\), depending on
\(a,N\), times an error smaller than every inverse power. The
sum of the conditional atypical fractions weighted by
\(w_\lambda\) is \(O(e^{-cM})\), which absorbs the same polynomial.
For heat variance between zero and \(2M\), the midpoint component
bounds the absolute conditional log density of the replacement
by \(C M^p(1+x^2)\) for fixed \(p=p(N)\), while the derivative
ratios have bounds \(C_l M^{-l/3}\). Thus the weighted quadrature
and conditional logarithm argument in (7)--(8) applies at zero.
At the hot endpoint the variance is in \([M,2M]\), so the true
conditional log also has a polynomial bound from the bounded
centres in these coordinates. Convolution of a test bounded by
\(1+x^2\) with this Gaussian gives derivative bounds
\(C_l M^{1-l/2}(1+x^2)\). The weighted duality argument in (9)
therefore applies as well. In these bounds \(N\) is fixed first,
then the derivative order is chosen to overcome its polynomial
cost. There is no factor depending on the number of labels.

We check the cost of forgetting \(I\). If the observed real output is \(x\), predict \(I\) by its interval index. For a uniformly random origin modulo \(W\) the expected absolute index error at fixed \(z,x\) is \(|x-z|/W\). For the true laws and the replacements before the final addition the mean distance is \(O(\sqrt{m_*})\) at either endpoint, uniformly over the mixture. The final broad component may depend on the origin but costs at most \(O(1+\sqrt{m_*}/W)\) in expected index error on its superpolynomially small branch. Average over the origin for the finitely many comparisons together to find one origin making all mean absolute index errors \(O(m_*^{-N-5})\). For an integer error \(E\) with mean absolute value \(\eta\le1/2\), \(H(E)\le (1+\eta)\log(1+\eta)-\eta\log\eta+\eta\log2\), by the geometric entropy bound and the sign bit. Consequently the conditional entropy of \(I\) given the observed output is \(O_N(m_*^{-N})\) in each law. The endpoint comparisons therefore hold without \(I\).

\emph{Score comparison.}
Forget the interval label before any score test. Denote by
\(\widetilde J_j(t)\) the Fisher information of the replacement
after forgetting that label. Its derivative ratio bounds persist
by summation. The tests in (10), including the derivative of the
averaged score, are bounded with \(l\)-th derivatives
\(O_l(M^{-l/3})\). Their translates have the same bounds, even
when a single summand lies far from zero. The bounded-test
comparison therefore allows exactly the integrations by parts
of Section 3.3 on the original \(r\) iid inputs. In particular
there is no need to couple the two different block decompositions.
For arbitrary fixed \(P\), the variance bound before multiplication
by \(r\) is
\[
 \widetilde J_r(t)\le (n/r)\widetilde J_n(t)+O_{P,N}(M^{-P}).
\]
The accumulated error in the entropy comparison is at most
\(O_{P,N}(r(M/n) M^{-P})=O_{P,N}(M^{1-P})\).
Take \(P>N+1\). With \(t_0=M/n\) this gives the precise comparison
\[
 \Gamma_n(X)\ge h_F(P_r(t_0))-h_F(P_n(t_0))-O_N(M^{-N})
\]
for the true hybrid sum laws, uniformly without an upper bound on
\(n/M\). The interval label has served only to compare entropies
at the endpoints.

Write \(T_j(t)=\sum_{i\le j}(W_i+\sqrt t G_i)\),
\(D^{(j)}=\sum_{i\le j}D_i\), and let \(J_j(t)\) be the
mean real Fisher information of \(T_j(t)\) given \(D^{(j)}\).
These are the true heated laws. Put
\(G_t=(r-1)J_{r-1}(t)-rJ_r(t)\). For positive \(t\) the
score projection proof of Section 2 applies to these hybrid
sums. Indeed differentiate the convolution in the real coordinate,
summing over label pairs, then divide by the joint density.
The label masses are constant in heat time. The leave-one
kernel is symmetric in the iid pairs with their noises. Thus
\(G_t\ge0\), and the squared distance of the full score to
a sum of one-input functions is at most \(2G_t\).

As \(t\to\infty\),
\[
 h(T_j(t)\mid D^{(j)})=\tfrac12\log(2\pi e jt)+o(1)
\]
for each fixed model and level. Bound the entropy below by
conditioning on all the shifts and above by the Gaussian
variance bound. Therefore the hot increment equals
\[
 \Gamma_n(X\bmod\Z d)+a_n+\tfrac12\int_{m_*/n}^\infty G_t\,dt
\]
by the heat derivative. This proves \eqref{quotient} for large
\(m_*\). For bounded \(m_*\) use
\(\Gamma_n(X)\ge\Gamma_n(X\bmod\Z d)\) by data processing of
\(I(X_{n+1};S_{n+1})\), enlarging \(C_N\). Drop the quotient
and take the supremum of the overlaps for (13).

For countable support truncate the input to increasing finite subsets of full limiting probability and condition. For each fixed \(j\), the resulting sum law converges in total variation and its masses are eventually bounded by twice the original masses, since the conditioning event for \(j\) inputs tends to probability one. Finite entropy and dominated convergence give entropy convergence, and the overlap at each fixed \(d\) is continuous in total variation. The same truncation applies to the quotient. This completes (13) and \eqref{quotient}. Equation (14) follows from the affinity estimate in this section. Finally, a deficit at least \(n^{-B}\) in (13) implies \(\lfloor n/k\rfloor\omega(p_k)\le C_N^{1/N}n^{B/N}\). Taking \(N>B/\epsilon\) and using \(\lfloor n/k\rfloor\ge n/(2k)\) gives the claimed obstruction. 

\end{proof}
\section{Eventual strictness without moment assumptions}

We first prove a uniform positive lower bound on the continuous
surplus, allowing arbitrarily distant shifts. Throughout this
section \(r=n+1\). We work with finite real inputs until the
last truncation. No constant in the new estimates depends on
their support diameter or cardinality.

\subsection{An atom obstructs a small Fisher gap}

Let \((D,W)\) be any finite-valued pair with \(D\) in an abelian
group and \(W\) real. Take iid standard Gaussians independent
of these iid pairs, and use the heated sums, labels, conditional
Fisher informations and gap \(G_t\) from the end of Section 6.
Put \(u(t)=rtJ_r(t)\).
Unlike in Section 2 no centering or variance normalization of
\(W\) is assumed.

\begin{lemma}\label{atomscore}
Suppose \((D,W)\) has an atom of mass at least \(0<a<1\).
For every fixed \(0<\eta<1/2\), whenever
\(\eta\le u(t)\le1-\eta\), one has
\[
       tG_t\ge c_{a,\eta} r^{1-R},
       \qquad R=R(a) .
\]
\end{lemma}
\begin{proof}
Put \(Z=r^{-1/2}\sum_i G_i\), \(U=T_r(t)/\sqrt{rt}\),
and let \(B\) be the score of \(U\) conditional on \(D^{(r)}\), evaluated at \(U\).
Writing \(u=u(t)\), Gaussian differentiation gives
\[
 B=-\E[Z\mid U,D^{(r)}],\qquad \E B^2=u,\qquad \E BZ=-u .
\]
In particular all fixed absolute moments of \(B\) are bounded
by Gaussian moments. The projection calculation in the proof of (3)
bounds the squared distance of \(B\) from sums of functions of
the individual inputs \((W_i,D_i,G_i)\) by \(2rtG_t\), by scaling the
score. We claim that with \(h(W_i,D_i)=\E[B\mid W_i,D_i]\) and
\(M=\sum_i h(W_i,D_i)\) this implies
\begin{equation}\label{affine}
               \E|B-(M-uZ)|^2\le4rtG_t .
\end{equation}

Indeed, condition on \(\mathbf W=((W_i,D_i))_{1\le i\le r}\) and expand
\(B=\sum_{l\ge0} b_l(\mathbf W)H_l(Z)\) in orthonormal Hermite
polynomials, \(H_1(z)=z\). Its projection on the centered
one-input spaces has constant-in-Gaussians part \(M\), and at
level \(l\ge1\) has squared norm
\[
             r^{-l}\sum_i\E\big(\E[b_l\mid W_i,D_i]\big)^2.
\]
This follows from \(\E[H_l(Z)\mid G_i]=r^{-l/2}H_l(G_i)\).
For \(l\ge2\) this retains at most half the norm squared.
At level one the retained squared norm is at most
\((\E b_1)^2+r^{-1}\Var(b_1)\) by orthogonality of centered
one-coordinate projections. Hence the error controls at least
half of \(\Var(b_1)\), and \(\E b_1=-u\).
The level-zero error is unchanged. This proves \eqref{affine}.

We record why \(M\) has bounded moments independently of \(r\).
For any even \(p\ge2\) write \(h_i=h(W_i,D_i)\),
\(v=\sum_i\E|h_i|^p\), and \(p'=p/(p-1)\). Then
\[
 v=\E B\sum_i(h_i^{p-1}-\E h_i^{p-1})
       \le \|B\|_p (C_p v)^{1/p'} .
\]
For the last inequality replace the expectations by independent
copies via Jensen, then insert independent fair signs on the
symmetric differences. Their conditional \(p'\)-moment is at
most the conditional second moment to the power \(p'/2\), hence
at most the sum of their absolute \(p'\)-powers. This proves
\(v=O_p(1)\). Interpolation with \(\sum_i\E h_i^2\le1\)
controls the corresponding sums for every exponent from two
to \(p\). In the expansion of \(\E M^p\) any singleton index
vanishes by independence and centering. Each remaining pattern
is bounded by a product of the preceding sums, as required.

Put \(B'=M-uZ\), \(e=(4rtG_t)^{1/2}\), and assume \(e\le1\)
since otherwise the desired bound follows immediately.
For each integer \(2\le l\le R\) we have exactly
\(\E[(B+Z)B^{l-1}]=0\), since \(B\) is a function of
\((U,D^{(r)})\). We cannot apply this conditional identity
directly to \(B'\). Instead replace the powers after integration:
\[
 |\E[(B'+Z)(B')^{l-1}-(B+Z)B^{l-1}]|
 \le l\|B'-B\|_2
       \big\|(|B|+|B'|+|Z|)^{l-1}\big\|_2\ll_R e.
\]
The second factor is bounded by the preceding estimates up to
order \(2R\). Consequently
\[
 \E(B')^l=-\E[Z(B')^{l-1}]+O_R(e)
       =u(l-1)\E(B')^{l-2}+O_R(e).
\]
The last equality is Gaussian integration by parts since \(M\)
is independent of \(Z\). The recursion compares the first \(R\)
moments of \(B'\) with those of \(N(0,u)\) to error \(O_R(e)\).
Passing to cumulants and removing the independent Gaussian gives
\[
 \Var M=u(1-u)+O_R(e),\qquad
 |\kappa_l(M)|\ll_R e\quad(3\le l\le R).
\]
Since \(M\) is a sum of \(r\) iid terms, the variable
\(Y=\sqrt{r/[u(1-u)]}\,h(W,D)\) has mean zero, variance
\(1+O_{R,\eta}(e)\), and higher cumulants through order \(R\)
bounded by \(C_{R,\eta}r^{R/2-1}e\).

No variable with an atom of mass at least \(a\) can have its
first \(R\) moments arbitrarily close to standard Gaussian moments.
Indeed put \(s=s(a)\) and
\(K(x,y)=\sum_{j=0}^{2s}H_j(x)H_j(y)\).
For the diagonal, the Hermite derivative and recurrence give
\[
 \frac{d}{dx}K(x,x)
 =2\sum_{j=1}^{2s}\sqrt j\,H_{j-1}(x)H_j(x)
 =2x\sum_{l=1}^s H_{2l-1}(x)^2 .
\]
Thus the minimum occurs at zero and equals
\[
 K(0,0)=\sum_{l=0}^s 4^{-l}\binom{2l}l
       =(2s+1)4^{-s}\binom{2s}s>1/a ,
\]
the last identity following by induction. Along a hypothetical
moment-matching sequence the atom positions are bounded by the
second moments, so pass to a limit \(x\) of those positions.
The fixed polynomial \(K(x,\cdot)^2\) has degree at most \(R\).
Its limiting expectation is \(K(x,x)\) by orthonormality,
but the atom alone contributes at least \(aK(x,x)^2\) in the
limit. This is impossible.

The variable \(Y\) retains an atom of mass at least \(a\).
By the moment-cumulant polynomials we conclude
\(r^{R/2-1}e\ge c_{a,\eta}>0\). Squaring proves the lemma.
\end{proof}

\subsection{A heat interval with a fixed amount of uncertainty}

Keep the integral from the proof of Theorem~\ref{overlap}
for the hybrid input \((D,W)\) constructed there. For
\(m_*=\lfloor n/k\rfloor\omega_d(p_k)\) sufficiently large,
\begin{equation}\label{hotretain}
 \Gamma_n(X)-\Gamma_n(X\bmod\Z d)-a_n
 \ge\tfrac12\int_{t_0}^\infty G_t\,dt
                 -C_N(1+m_*)^{-N},\qquad t_0=m_*/n .
\end{equation}
We show \(u(t_0)\le1-c_0\) for an absolute \(c_0>0\).
Since \(B=-\E[Z\mid U,D^{(r)}]\), the complement \(1-u(t_0)\) is
the minimum squared prediction error of \(Z\) from \((U,D^{(r)})\).
Reveal also the mixture components of all the blocks in the
proof of Theorem~\ref{overlap}, including the leftover singletons.
With probability at least half the number \(m\) of fair pairs
lies in \([m_*/2,2m_*]\). On each such component the sum label
is fixed because each pair differs by \(d\). The real observation
after subtracting a known shift is
\[
                     Z+V/\sqrt{rt_0},\qquad
                  V\sim\operatorname{Bin}(m,1/2).
\]
Generate two independent candidates \(V_1,V_2\) and select one by
a fair coin. Reveal both candidates but keep the coin hidden.
With absolute positive probability the separation
\(|V_1-V_2|/\sqrt{rt_0}\) lies between two positive absolute
constants. Indeed the difference has second moment \(m/2\) and
fourth moment \(O(m^2)\) by independence, so apply the second
moment bound to its square and Markov to the upper tail.
At such a separation the conditional squared error, averaged over
the observation, is bounded below by an absolute constant.
For a separation \(v\) this error is
\[
 \frac{v^2}{2}\int_{\R}
       \frac{\varphi(x)\varphi(x-v)}
            {\varphi(x)+\varphi(x-v)}\,dx ,
\]
with \(\varphi\) the standard normal density, by the posterior
variance of the coin. The integral has a positive lower bound
on a compact interval of separations, by restricting to \([0,1]\).
Revealing information only decreased the error. This proves
the claim.

For finite support \(u(t)\) is continuous and tends to one at
infinity, since predicting \(Z\) by \(U-\E U\) has error
\(\Var(W)/t\). Choose \(0<\eta<c_0/3\) with \(\eta<1/4\).
After \(t_0\), let \(t_2\) be the first hit of \(1-\eta\)
and \(t_1\) the last preceding hit of \(1-2\eta\).
Fisher information decreases on adding independent Gaussian
noise by score projection, whence
\[
 \frac{t_2}{t_1}\ge\frac{u(t_2)}{u(t_1)}
                      =\frac{1-\eta}{1-2\eta}.
\]
Lemma~\ref{atomscore} integrated on this interval in logarithmic
time, with nonnegativity elsewhere, proves the stronger estimate
\begin{equation}\label{positive}
 \Gamma_n(X)-\Gamma_n(X\bmod\Z d)-a_n
 \ge c_a(n+1)^{1-R}
       -C_N(1+\lfloor n/k\rfloor\omega_d(p_k))^{-N}
\end{equation}
whenever the largest atom is at least \(0<a<1\). Here \(d\) is
any infinite-order displacement and \(R=R(a)\). For bounded \(m_*\) enlarge
\(C_N\) as in the proof of \eqref{quotient}, taking \(c_a\le1\).

\begin{proof}[Proof of Theorems~\ref{rank} and~\ref{eventual}]
For countable support truncate as in Theorem~\ref{overlap},
retaining the largest atom. Its conditional mass only increases.
At fixed \(n,k\) the entropies converge and each overlap varies
continuously in total variation, so \eqref{positive} holds
without any support restriction.

Return to the notation of Theorem~\ref{rank}. Apply
\eqref{positive} successively to the images of \(X\) modulo
\(H_i=\sum_{j=1}^i\Z v_j\), starting with \(H_0=0\).
At step \(i<d\), the image of \(v_{i+1}\) has infinite order
by rational independence. The image of \(x_0\) has mass at
least \(a\) and that of \(x_{i+1}\) has mass at least \(b\).
Thus at block length one the overlap for this displacement is
at least \(b\). Choose \(N=R+1\) and absorb the error once
\(n\ge n_0(a,b)\), decreasing \(c_a\) by a factor of two.
The same estimates apply at every step. The quotient increments
telescope, giving exactly the rank bound. In the torsion-free
case one step with any two distinct atoms proves
Theorem~\ref{eventual}.
\end{proof}

\subsection{When is the normalized entropy bounded?}

Let \(x_0\) be any support point, put \(Z=X-x_0\), and let
\(L\) be the group generated by the support of \(Z\). This removes
the irrelevant translation even when \(x_0\) has infinite order.

At rank zero the unnormalized increments themselves are
strictly positive at every order, except for the uniform laws
on cosets of finite subgroups. Indeed if
\(I(X_{n+1};S_{n+1})=0\), the translates of the law of \(S_n\)
by any two support points agree. Thus the law of the sum of
\(n\) copies of \(Z\) is invariant under \(L\). A positive
atom forces \(L\) to be finite and this law to be uniform on
\(L\). Each nontrivial Fourier coefficient of the law of \(Z\)
has zero \(n\)-th power, hence vanishes. Conversely a uniform
coset law gives constant entropy.

\begin{cor}\label{dichotomy}
Suppose \(L\) has finite rational rank \(d\), possibly zero.
Then \(H(S_n)-(d/2)\log n\) has a limit in \(\R\cup\{+\infty\}\).
The limit is finite if and only if \(L\) is finitely generated
and the image of \(Z\) in its free quotient has finite second moment
in lattice coordinates. In that case write \(L\simeq\Z^d\oplus F\) with \(F\) finite
and let \(\Sigma\) be the covariance in the free coordinates.
Then, with the empty determinant equal to one,
\[
 \lim_{n\to\infty}\big(H(S_n)-\tfrac d2\log n\big)
    =\log|F|+\tfrac12\log\big((2\pi e)^d\det\Sigma\big),
 \qquad n\Gamma_n(X)\to d/2.
\]
In particular the leading coefficient in Theorem~\ref{rank}
is sharp in every finite positive rank. In the finite-limit
case with \(d>0\), writing the limit as \(C_X\), we have
\[
  C_X-\left(H(S_n)-\tfrac d2\log n\right)
              \ge c'_X n^{2-R(a)}
\]
for all sufficiently large \(n\), with \(a\) the largest atom.
\end{cor}
\begin{proof}
Existence follows from eventual monotonicity, or from conditioning
if \(d=0\). Take a subgroup \(H\) generated by \(d\) independent
support differences based at \(x_0\). For \(d=0\) use \(H=0\).
Summing Theorem~\ref{rank} from any sufficiently late order shows
\[
 H(S_n)-\tfrac d2\log n
 \ \ge\ H(Z_1+\cdots+Z_n\bmod H)-O_X(1).
\]
For \(d=0\) this comparison is exact. If \(L\) is not finitely
generated, \(L/H\) is infinite. On this quotient the sum laws
become asymptotically invariant in total variation under every
fixed translation. Indeed for any nonzero support point \(v\)
in the quotient, the atom at zero and the atom at \(v\) give
positive mixture weight to a fair pair of step \(v\).
The number of such pairs tends to infinity in probability.
Conditional on the mixture choices, translation by \(v\) costs
at most the largest binomial mass by unimodality, even after
reduction by a finite period. This proves the assertion for
the generators and hence by the triangle inequality for all
fixed translations. Translating a maximal atom to any fixed
number of distinct positions now shows that its mass tends to
zero. Thus the quotient entropy diverges.

If \(L\) is finitely generated, identify it with
\(\Z^d\oplus F\) for finite \(F\), and write \(V\) for the
free coordinate of \(Z\). For finite second moment, adding
an independent uniform unit cube to the free sum and bounding
its entropy by the Gaussian with the same covariance gives
\(H(S_n)\le(d/2)\log n+O_X(1)\), including the cost
\(\log|F|\). This also covers rank zero.

We include the matching limit calculation to distinguish it
from the strict increment. In the finite second moment case the
unit cube argument gives the asserted upper limit, since the free
covariance after scaling tends to \(\Sigma\), positive definite
when \(d>0\) by generation. Write \(p_n(z,f)\) for the law of
the sum of \(n\) copies of \(Z\), \(\mu=\E V\), and \(\varphi\)
for the centered Gaussian density of covariance \(\Sigma\).
For \(d>0\) one has uniformly in the sites
\[
 n^{d/2}p_n(z,f)=
    |F|^{-1}\varphi((z-n\mu)/\sqrt n)+o(1).
\]
Indeed use Fourier inversion on the torus times the finite dual.
Since the support contains zero and generates \(L\), the only
character of modulus-one expectation is the trivial character.
Off any neighbourhood of it compactness gives exponential decay.
On the trivial finite character, the centered transform at
\(t\) is \(1-t^{\mathsf T}\Sigma t/2+o(\|t\|^2)\).
After the change \(t=u/\sqrt n\), the \(n\)-th powers converge
in \(L^1(du)\) on the expanding rescaled neighbourhood by a
Gaussian majorant. This gives the uniform error. For \(d=0\)
finite Fourier inversion alone gives convergence to Haar.

For a fixed ball in the rescaled free coordinates, sum
\(-p_n\log(n^{d/2}p_n)\) inside it. Uniform convergence and
Riemann sums give the integral of
\(-\varphi\log(\varphi/|F|)\) on the ball. Outside a sufficiently
large fixed ball all the summands are nonnegative for sufficiently
large \(n\), by the same uniform estimate. Increasing the radius
gives the lower limit, with no tail entropy continuity assumption.

For infinite second moment let \(\phi\) be the characteristic
function of \(V\) in radians. On \([-\pi,\pi]^d\),
\[
 1-|\phi(t)|^2
  =\E[1-\cos(t\cdot(V-V'))]\ge c_X\|t\|^2
\]
for an independent copy \(V'\). Near zero keep finitely many
spanning differences. Elsewhere use compactness and generation
of \(\Z^d\) by the differences. The directions \(u\) with
\(\E|u\cdot(V-V')|^2<\infty\) form a proper linear subspace,
since conditioning on a single atom of \(V'\) would otherwise
give finite second moment. By Fatou, for almost every \(u\),
\(n(1-|\phi(u/\sqrt n)|^2)\to\infty\).
Fourier inversion and dominated convergence with the majorant
\(e^{-c_X\|u\|^2/2}\) therefore give
\[
 \sup_z\Pr\left(\sum_{i=1}^n V_i=z\right)
 \le (2\pi)^{-d}\int_{[-\pi,\pi]^d}|\phi(t)|^n\,dt
       =o(n^{-d/2}).
\]
The entropy lower bound by minus the logarithm of the largest
mass proves divergence in the remaining case.

Finally \(\Gamma_n=I(X_1;S_{n+1})\) decreases by data
processing. When the normalized entropy converges to a finite
limit, the difference between orders \(\lfloor cn\rfloor\)
and \(n\) tends to \((d/2)\log c\) for every fixed \(c>0\).
Averaging increments on either side of \(n\) and letting
\(c\) approach one from both sides proves the claimed limit.
The last inequality follows by summing the positive surplus
in Theorem~\ref{rank} from \(n\) through \(2n-1\).
\end{proof}

\begingroup\raggedright
\endgroup
\end{document}